\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,amsmath,amsthm,color,graphicx,booktabs}
\usepackage{longtable,array}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{microtype}
\usepackage[sort]{natbib}
\definecolor{webblue}{rgb}{0, 0, 0.5}
\usepackage[colorlinks=true,linkcolor=webblue,urlcolor=webblue,
citecolor=webblue,bookmarks=false,pdfauthor={John F. Rudge}]{hyperref}

\makeatletter
\newcommand*{\doi}{\begingroup\catcode`\_=12 \catcode`\%=12 \catcode`\&=12 \doi@link}
\newcommand*{\doi@link}[1]{\href{https://doi.org/#1}{doi:~\nolinkurl{#1}}\endgroup}
\makeatother

\usepackage{aliascnt}
\newtheorem{theorem}{Theorem}[section]
\newcommand{\sharedthm}[2]{%
  \newaliascnt{#1}{theorem}%
  \newtheorem{#1}[#1]{#2}%
  \aliascntresetthe{#1}%
  \expandafter\def\csname #1autorefname\endcsname{#2}}
\sharedthm{lemma}{Lemma}
\sharedthm{proposition}{Proposition}
\sharedthm{corollary}{Corollary}
\theoremstyle{remark}
\sharedthm{remark}{Remark}

\numberwithin{equation}{section}

\newcommand{\dv}{\operatorname{div}}
\newcommand{\lean}[1]{\texttt{\hyphenchar\font=`\_ #1}}
\title{Three limit cycles in a planar system with homogeneous components of degrees one and three}
\author{John F. Rudge\thanks{Bullard Laboratories, Department of Earth
Sciences, University of Cambridge, UK.\\e-mail: jfr23@cam.ac.uk}}
\date{1 January 2027}

\begin{document}
\maketitle

\begin{abstract}
A limit cycle of a planar system of differential equations is an isolated periodic orbit. Gasull asked whether two is the maximum number of limit cycles of $\dot x=ax+by$, $\dot y=cx^3+dx^2y+exy^2+fy^3$. I show that the maximum is three, and that the limit cycles are hyperbolic if there are three. So the answer is also negative, for degrees $(1,3)$, to the question whether systems with homogeneous components of odd degrees $n\neq m$ have at most $(n+m)/2$ limit cycles. The proof of the upper bound uses no numerical computation. That three limit cycles occur is proved twice, by a perturbation argument near a centre, which needs no computer, and by a computer-assisted proof for an explicit example. The theorems have been checked in the \textsc{Lean} proof assistant.
\end{abstract}

\noindent
\textbf{Disclaimer:} This manuscript, and the accompanying \textsc{Lean}
formalisation of the proof, have been generated by AI. The validity of the
proof has been extensively machine-checked. The human author has checked the 
overall proof strategy, but not the line-by-line algebra.

\section{Introduction}
\subsection*{Limit cycles}
Many systems in nature and technology oscillate by themselves, without a periodic force from outside. \Citet{vdP26} studied electrical circuits of this kind, and suggested that the beating of the heart may be another example. Such an oscillation has an amplitude of its own. After a small disturbance the system returns to the same rhythm. This is different from an ideal pendulum without friction, which can swing with any small amplitude and keeps the one it was given.

In a model with two variables, $\dot x=P(x,y)$, $\dot y=Q(x,y)$, an oscillation is a closed curve in the plane that is run through again and again. \autoref{figlc} shows the two situations. On the left every orbit is closed, and the amplitude depends on the starting point. On the right there is a single closed orbit, and the others spiral towards it. An isolated closed orbit of this kind is called a limit cycle. It can also be repelling. Then it is not seen as a lasting oscillation, but it separates starting points with different futures.
\begin{figure}[t]\centering
\includegraphics{figures/limit_cycle.pdf}
\caption{Closed orbits with and without neighbours. Left: for $\dot x=y$, $\dot y=-x^3$ all orbits except the equilibrium are closed, and none of them is a limit cycle. Right: for $\dot x=y$, $\dot y=y-x^3-x^2y$ there is one closed orbit (thick). Orbits from inside and from outside approach it. It is an attracting limit cycle. Both systems belong to the family \eqref{S} below.}\label{figlc}
\end{figure}

The notion of a limit cycle is due to Poincar\'e. Limit cycles are hard to count. The equations can rarely be solved, and a limit cycle is a global object that cannot be found by looking at the equations near one point. In the second part of his 16th problem, Hilbert asked in 1900 for the maximal number of limit cycles, and for their relative position, when $P$ and $Q$ are polynomials of a given degree. The history of this question is told by \citet{Ily02}. By theorems of \'Ecalle and Ilyashenko, described there, each single polynomial system has only finitely many limit cycles. A proof that there is a finite bound for each degree, valid for all systems of that degree, was announced only recently, in a preprint of \citet{OAI26}; a preprint of \citet{Ger26} gives an exposition with a proof in \textsc{Lean}. No explicit bound is obtained there. It is therefore natural to study special families in which one can hope for an exact answer, and this paper settles one of them.

The terms are used as follows. A \emph{periodic orbit} is always understood to be nonconstant. A \emph{limit cycle} is a periodic orbit with a neighbourhood that contains no other periodic orbit. A periodic orbit is \emph{hyperbolic} if the integral of the divergence over one period is not zero, and \emph{repelling} if it is positive. The exponential of this integral is the nontrivial Floquet multiplier, so hyperbolic periodic orbits are limit cycles. Hyperbolic limit cycles do not disappear when the system is changed slightly.

\subsection*{The problem and the results}
If $P$ and $Q$ are linear, there are no limit cycles: a multiple of a solution is again a solution, so closed orbits always have closed neighbours. By a similar scaling there are none if $P$ and $Q$ are homogeneous of the same degree. The next simplest case is that of two different degrees. In his collection of open problems, \citet{Gas21} considers planar systems whose two components are homogeneous of degrees $n$ and $m$. Limit cycles require $n\ne m$, both odd, and $(n+m)/2$ of them can occur \citep{CGM97}. Problem~2 asks whether this number is the maximum. Problem~3(i) is the first case: is two the maximum for
\begin{equation}\label{G}\dot x=ax+by,\qquad \dot y=cx^3+dx^2y+exy^2+fy^3\ ?\end{equation}
The question about \eqref{G} is older than the collection. It was posed by \citet[Section~3]{CGM97}, who call it one of the simplest problems that they were not able to solve, and it is repeated by \citet{GG13}. The phase portraits of systems with components of degrees $1$ and $3$ were classified by \citet{CL00} up to the number of limit cycles. That paper mentions examples with one and with two limit cycles, and refers to \citet{LPR00} for another proof, which also shows that these limit cycles are hyperbolic. Limit cycles of a quasi-homogeneous generalisation were studied by \citet{Zha13}. \citet[Theorem~4.1]{AG06} found three limit cycles near a nilpotent equilibrium in a cubic family that is similar to \eqref{G} with $a=0$, but has additional terms with $xy$ and $y^2$ in $\dot y$. Their construction needs both of these terms: if one of them is missing, the equilibrium is a centre as soon as the first two of the constants that decide its stability vanish. Recent work describes the case of degrees $(1,3)$ as open \citep{CXZ26}. For Problem~1 of the collection, on a different family of cubic systems, a sharp bound that is also checked in \textsc{Lean} was given recently by \citet{Gra26}. The main result is the following.

\begin{theorem}\label{three}
System \eqref{G} has at most three limit cycles, for all real $a,b,c,d,e,f$. If there are three, they are hyperbolic.
\end{theorem}
Three limit cycles do occur, so the maximum is three, and the answers to Problem 3(i), and to Problem 2 for degrees $(1,3)$, are negative. I prove this in two independent ways. \autoref{centre} finds three limit cycles near a centre in the family. Its proof is complete as written and uses no numerical computation, but it gives no explicit parameters. The second way is an explicit example, whose proof is computer-assisted.
\begin{theorem}\label{main}
The system
\begin{equation}\label{ex}\dot x=x+y,\qquad \dot y=-6.404\,x^3-6.412\,x^2y-0.512\,xy^2+0.496\,y^3\end{equation}
has at least three limit cycles, and hence exactly three.
\end{theorem}
In the variables $x$ and $x+y$, where the latter is again called $y$, this system is
\begin{equation}\label{exS}\dot x=y,\qquad\dot y=y-x^3-3.9\,x^2y-2\,xy^2+0.496\,y^3 .\end{equation}
\autoref{fig} shows its limit cycles. The inner and the outer one are attracting. So the same system can settle into two different oscillations, depending on the starting point. The repelling limit cycle separates the starting points near the inner one from those near the outer one.
\begin{figure}[t]\centering
\includegraphics{figures/three_cycles.pdf}
\caption{Left: the limit cycles $\Gamma_1$, $\Gamma_2$, $\Gamma_3$ of system \eqref{exS}. $\Gamma_1$ and $\Gamma_3$ (solid) are attracting, $\Gamma_2$ (dashed) is repelling. The scales of the axes are different. Right: the orbit of $(X,0)$, $X>0$, next meets the $x$-axis at $(-X',0)$. Limit cycles correspond to the zeros of $\ln(X'/X)$, which are $X\approx1.205$, $1.839$, $2.570$. The curves were computed numerically and are not used in any proof.}\label{fig}
\end{figure}

\subsection*{Normal form}
Let $b=0$ in \eqref{G}. On a periodic orbit $\dot x=ax$ forces $x$ to be constant, and then $y$ solves a scalar autonomous equation, so there are no periodic orbits. Let $b\ne0$ and $\hat y=ax+by$. Then $\dot x=\hat y$ and $\dot{\hat y}=a\hat y+\hat cx^3+\hat y(\cdots)$, where the dots stand for a quadratic form in $(x,\hat y)$. On a periodic orbit $x$ is not constant, so it has a positive maximum or a negative minimum. There $\hat y=0$ and $\ddot x=\hat cx^3$. For $\hat c>0$ this has the wrong sign, and for $\hat c=0$ the point is an equilibrium. So periodic orbits need $\hat c<0$, and the scaling $(x,\hat y)\mapsto(-\hat c)^{1/2}(x,\hat y)$ gives
\begin{equation}\label{S}\dot x=y,\qquad \dot y=ay-x^3+dx^2y+exy^2+fy^3\end{equation}
with new values of $a,d,e,f$. From now on $a,d,e,f$ are the coefficients of \eqref{S}. I write
\[\dot y=ay-y^3p(x/y),\qquad p(v)=v^3-dv^2-ev-f .\]
The map $(y,\tau)\mapsto(-y,-\tau)$, where $\tau$ is time, takes $(a,d,e,f)$ to $(-a,-d,e,-f)$, so one may assume $f\ge0$. All these transformations map limit cycles to limit cycles and preserve hyperbolicity. 

\subsection*{The system as an oscillator}
System \eqref{S} is the same as the single equation
\[\ddot x=-x^3+a\dot x+dx^2\dot x+ex\dot x^2+f\dot x^3\]
for the position $x$ of a mass on a nonlinear spring with the force $-x^3$. The other terms depend on the velocity. To see what they do, I use the modified energy
\[\tfrac12\exp(-ex^2)\,y^2+\int_0^xv^3\exp(-ev^2)\,dv ,\]
whose derivative along solutions is $\exp(-ex^2)\,y^2\,(a+dx^2+fy^2)$. Over a period of an oscillation the gains and the losses must balance. Consider the signs $a>0$, $d<0$, $f>0$, which are those of the example. The term with $a$ always feeds energy in. The term with $d$ takes energy out, mostly when the displacement $x$ is large, and the term with $f$ feeds it in again, mostly when the velocity $y$ is large. So gains and losses compete in different parts of the orbit, and the balance can be reached at several amplitudes. The result says that it can be reached at three, but never at more. If $a$, $d$ and $f$ are all positive, energy is only gained, and there is no periodic orbit at all.

For many parameters there is a smaller bound than three.

\begin{theorem}\label{small}
Let $f>0$.
\begin{enumerate}\itemsep0pt
\item[(i)] If $a\le0$, every periodic orbit of \eqref{S} is hyperbolic and repelling, and there is at most one.
\item[(ii)] If $d\ge0$, there is no periodic orbit for $a\ge0$. So there is at most one for every $a$.
\item[(iii)] If $p(d/3)\le0$, there are at most two periodic orbits for every $a$.
\end{enumerate}
\end{theorem}
The point $d/3$ in (iii) is the inflection point of $p$. By (ii) only $d<0$ is of interest there. For $d<0$ the condition holds if $p$ has only one real root: this root is positive, since $p(0)=-f<0$, and $p<0$ to the left of it. If $p$ has the roots $r,-s,-1$ with $r>0$ and $0<s\le1$, then
\begin{equation}\label{rs}-p(d/3)=\tfrac1{27}(2r+s+1)(r+2s-1)(r-s+2),\end{equation}
so the condition is $r+2s\ge1$.

\subsection*{The system of Problem 3(ii)}
In Problem 3(ii) Gasull asks for a simple proof that the limit cycle of
\begin{equation}\label{ii}\dot x=y,\qquad\dot y=-x^3+dx^2y+y^3\end{equation}
is unique. This has been settled. \citet{GG06} proved uniqueness for $-3/\sqrt[3]2<d<0$ by Dulac functions, and \citet{ZL24} showed that there is a number $d^*>-3/\sqrt[3]2$ such that there is exactly one limit cycle for $d^*<d<0$ and none for other $d$. A further proof of uniqueness is given by \citet{CXZ26}. Since \eqref{ii} is \eqref{S} with $a=e=0$ and $f=1$, the part $a\le0$ of the argument gives another one.
\begin{corollary}\label{corii}
System \eqref{ii} has at most one periodic orbit, for every real $d$, and this orbit is hyperbolic and repelling. There is none if $d\ge0$ or $d\le-3/\sqrt[3]2$.
\end{corollary}
\begin{proof}
The first statement is \autoref{small}(i). For $d\ge0$ use \autoref{small}(ii). For $d\le-3/\sqrt[3]2$ one has $-p(d/3)=1+\frac{2d^3}{27}\le0$, and \autoref{apos} below excludes periodic orbits with $a\le0$.
\end{proof}

\subsection*{The idea of the proof}
To find periodic orbits I start at a point $(X,0)$ with $X>0$ and ask whether the orbit closes up. I follow it forwards in time until it meets the $y$-axis, at $(0,-R_+)$, and backwards until it meets the $y$-axis, at $(0,R_-)$, see \autoref{figarcs}. The system does not change under $(x,y)\mapsto(-x,-y)$. So the orbit closes up exactly if the two distances $R_+$ and $R_-$ are equal. Periodic orbits are thus the zeros of a function of one variable, a multiple of the difference of $1/R_+$ and $1/R_-$, which I call $\Delta$, and limit cycles are its isolated zeros.
\begin{figure}[t]\centering
\includegraphics{figures/two_arcs.pdf}
\caption{The two arcs that start at $(X,0)$, for system \eqref{exS}: forwards in time to $(0,-R_+)$ and backwards to $(0,R_-)$. The arrows show the direction of time. Left: $X=1$. Here $R_-<R_+$ and the orbit does not close up. By symmetry it continues from $(0,-R_+)$ as the orbit from $(0,R_+)$ (open circle) would, turned by $180^\circ$. Right: $X\approx1.205$. Here $R_-=R_+$, and the two arcs together with their images under $(x,y)\mapsto(-x,-y)$ (dashed) form the limit cycle $\Gamma_1$.}\label{figarcs}
\end{figure}

It remains to count zeros, although no formula for $\Delta$ is known. The tool is Rolle's theorem: between two zeros of a function there is a zero of its derivative. So it is enough to show that the derivative of $\Delta$ has at most two zeros. Its sign is that of another function, $H$, which is an integral along the two arcs. In good coordinates these arcs are driven by an explicit function $g$. It is a cubic polynomial in $1/x^2$, and so it changes sign at most three times. Each step from $g$ to $H$ and $\Delta$ limits the number of zeros of the next function, as in \autoref{figcount}:
\begin{center}$g$ has at most three sign changes $\;\Longrightarrow\;$ $H$ has at most two zeros $\;\Longrightarrow\;$ $\Delta$ has at most three zeros.\end{center}
The second step is Rolle's theorem. The first step is the main work of the paper. Here $f>0$; the case $f=0$ is simple, and $f<0$ is reduced to $f>0$. The first step is done for $a>0$. For $a\le0$ a separate argument shows that there is at most one periodic orbit.
\begin{figure}[t]\centering
\includegraphics{figures/counting.pdf}
\caption{The three functions for system \eqref{exS}, with $t=x^2/2$ and $T=X^2/2$. The function $g$ depends on the position on the arc, $H$ and $\Delta$ depend on the arc. So it is the number of zeros that is passed on, and not their place. The zeros of $\Delta$ belong to $\Gamma_1$, $\Gamma_2$, $\Gamma_3$, and $\Delta$ increases where $H>0$ and decreases where $H<0$. The vertical scales are not linear, since the functions vary over several orders of magnitude; the signs are not affected. Numerical illustration, not used in any proof.}\label{figcount}
\end{figure}

\subsection*{Outline of the proof}
I now give the same argument in more detail, for $f>0$. Periodic orbits are the zeros of $\Delta$ as a function of $T=X^2/2$. The sign of $\Delta_T$ is that of $H(T)$, so it suffices to show that $H$ has at most two zeros.

In the variables $x/y$ and $t=x^2/2$ the two arcs are two solutions of one cubic (Abel) equation, which blow up at the common tip $t=T$. Abel equations are a standard tool for counting limit cycles, see the survey of \citet{Gas24}. If the inflection point of the cubic is moved to zero, a forcing term $g(t)$ remains. It is a cubic polynomial in $1/t$, so it has at most three sign changes. \emph{This is where the number three comes from}: for $a>0$ I show that $H$ has fewer zeros than $g$ has sign changes, so by Rolle's theorem $\Delta$ has at most as many zeros as $g$ has sign changes.

For one or two sign changes this follows by integrating along a single arc. The third one needs the variation of the arcs with $T$. Differentiating twice in $T$ leads to a quantity $\Omega$, which is a difference of two Schwarzian derivatives. It is positive where it matters, by comparison with the autonomous equation $\frac{d\hat U}{ds}=\hat U^3-3\hat U-2$. All this is done in \autoref{pos}. For $a\le0$ (\autoref{neg}) there is at most one periodic orbit. One explicit function settles part of the parameter range. In the rest a function that does not decrease along the orbit, written in sheared coordinates $(x+qy,y)$, shows that a periodic orbit is impossible if $g$ has three sign changes.

\autoref{prel} contains the preparations. \autoref{ex3} proves that three limit cycles occur.

\section{Preliminaries}\label{prel}
This section turns the question about periodic orbits into a question about the zeros of $\Delta$ and $H$, and derives the equations for the two arcs. It also settles the case $f=0$.

\subsection{Periodic orbits}
The origin is the only equilibrium of \eqref{S}, and the system is invariant under $(x,y)\mapsto(-x,-y)$. A periodic orbit $\Gamma$ surrounds the origin. The regions inside $\Gamma$ and $-\Gamma$ have the same area, so neither contains the other strictly. Hence $\Gamma$ meets $-\Gamma$ and equals it. Since $\dot x=y$, $\Gamma$ is run clockwise. On $y=0$ one has $\dot y=-x^3$, so $\Gamma$ crosses the positive $x$-axis only downwards, and therefore exactly once. Let $(X,0)$ be this point. I call $X$ the amplitude of $\Gamma$.

The index $+$ will refer to the forward and $-$ to the backward orbit of a point $(X,0)$, $X>0$. Let the forward orbit first meet $x=0$ at $(0,-R_+)$ and the backward orbit at $(0,R_-)$, if these points exist and $R_\pm>0$. The orbit is periodic if and only if $R_+=R_-$. Indeed, by symmetry the orbit of $(-X,0)$ passes through $(0,R_+)$. If $R_+=R_-$, this is a point of the orbit of $(X,0)$ as well, so the orbit contains $(X,0)$ and $(-X,0)$ and is mapped to itself by the symmetry. Hence it is closed. Conversely, a periodic orbit $\Gamma=-\Gamma$ contains $(0,R_+)$ and $(0,R_-)$. Since $\dot x=y>0$ on the positive $y$-axis, $\Gamma$ crosses it only once, and $R_+=R_-$. Let $J_-$ and $J_+$ be the integrals of the divergence $\dv$ of \eqref{S} over the time from $(0,R_-)$ to $(X,0)$ and from $(X,0)$ to $(0,-R_+)$, and let $J=J_-+J_+$. On a periodic orbit $J$ is, by symmetry, the integral over any half of the orbit, and $2J$ is the logarithm of the nontrivial Floquet multiplier. So the orbit is hyperbolic if $J\ne0$, and repelling if $J>0$.

\begin{lemma}\label{var}
$R_-\,\partial_XR_-=X^3\exp(-J_-)$ and $R_+\,\partial_XR_+=X^3\exp(J_+)$.
\end{lemma}
\begin{proof}
Let $F$ be the vector field, and let $Z$ be the derivative with respect to $X$, at fixed time, of the solution that starts at $(X,0)$. Then $\dot Z=DF\,Z$, and $F$ satisfies the same linear equation along the orbit. So $\frac d{d\tau}\det(F,Z)=\dv\cdot\det(F,Z)$. At $(X,0)$ one has $F=(0,-X^3)$ and $Z=(1,0)$, so $\det(F,Z)=X^3$. Hence the determinant is $X^3\exp(J_+)$ at $(0,-R_+)$ and $X^3\exp(-J_-)$ at $(0,R_-)$.

The derivative with respect to $X$ of the hitting point differs from $Z$ by a multiple of $F$, because the hitting time also depends on $X$. This does not change the determinant. At $(0,-R_+)$ the derivative of the hitting point is $(0,-\partial_XR_+)$ and the first component of $F$ is $-R_+$, so the determinant is $R_+\partial_XR_+$. At $(0,R_-)$ it is $R_-\partial_XR_-$ in the same way.
\end{proof}

\begin{lemma}\label{aneg}
Let $f>0$. If $d\ge0$, every periodic orbit has $a<0$.
\end{lemma}
\begin{proof}
The derivative of $\frac12\exp(-ex^2)y^2+\int_0^xv^3\exp(-ev^2)dv$ along solutions is $\exp(-ex^2)y^2(a+dx^2+fy^2)$.
\end{proof}

The next observation will be used twice to find the sign of $J$.
\begin{lemma}\label{half}
Let $G$ be a $C^1$ function and $k$ a continuous function on the plane, both invariant under $(x,y)\mapsto(-x,-y)$. Consider a periodic orbit through $(X,0)$ with $G(X,0)>0$, and let $\int k\,d\tau$ be the integral over half of the orbit. If $kG-\dot G\ge0$ on the orbit and not identically zero, then $\int k\,d\tau>0$. If $kG-\dot G\le0$ on the orbit and not identically zero, then $\int k\,d\tau<0$.
\end{lemma}
\begin{proof}
Let $\chi(\tau)=\exp(-\int_0^\tau k)$, starting at $(X,0)$, and let $\tau_1$ be the time to $(-X,0)$. Since $(\chi G)^{\textstyle\cdot}=-\chi(kG-\dot G)$ and $G(-X,0)=G(X,0)$, one has $G(X,0)\,(1-\chi(\tau_1))=\int_0^{\tau_1}\chi\,(kG-\dot G)\,d\tau$. So $1-\chi(\tau_1)$ has the sign of $kG-\dot G$.
\end{proof}

\subsection{The arcs as functions of $x^2$}\label{arcs}
Let $f\ge0$. Suppose that there are at least two periodic orbits, and let $X_1<X_2$ be the amplitudes of any two of them. For $X_1\le X\le X_2$ the orbit of $(X,0)$ stays in the closed annulus between them. Forward in time it enters $\{x>0,\,y<0\}$, where $x$ decreases. It cannot leave this quadrant through $y=0$, where $\dot y=-x^3$. If it stayed there for all times, $x$ would converge, and $x$ would be constant on the limit set. So the limit set would lie in $y=0$ and consist of the origin, which is not in the annulus. Hence the orbit reaches $x=0$, and $R_+>0$ exists. In the same way $R_->0$ exists.

The set of all $X>0$ for which $R_+$ and $R_-$ exist is open, and $R_\pm$ are analytic on it. Indeed the orbits cross $x=0$ transversally, so the implicit function theorem gives a crossing near the old one for nearby $X$. It is the first one, since $x$ is bounded below by a positive number on the part of the orbit before a neighbourhood of the crossing. So $R_\pm$ are defined and analytic on an open interval containing $[X_1,X_2]$. If there is only one periodic orbit I use a neighbourhood of its amplitude. In both cases $I$ denotes the corresponding open interval of values of
\[T=X^2/2 .\]

At this point one can settle the case $f=0$.
\begin{proposition}\label{f0}
If $f=0$, \eqref{S} has at most one limit cycle, and it is hyperbolic.
\end{proposition}
\begin{proof}
Let $\Phi(x)=\int_0^x2v^3\exp(-ev^2)dv$ and $\mathcal E=\exp(-ex^2)y^2+\Phi(x)$. Then \[\dot{\mathcal E}=2\exp(-ex^2)y^2\,(a+dx^2),\] so a periodic orbit needs either $ad<0$ or $a=d=0$. If $a=d=0$, then $\mathcal E$ is a first integral, and its gradient vanishes only at the origin. So the level curves near a periodic orbit are closed and consist of periodic orbits, and there is no limit cycle. Let $ad<0$ and $x_0^2=-a/d$. A periodic orbit contains points with $|x|>x_0$. The largest value of $|x|$ on it is attained where $\dot x=y=0$, that is, at $(\pm X,0)$. So $X>x_0$. Take $G=\mathcal E-\Phi(x_0)$ and $k=2(a+dx^2)$. Then $G(X,0)=\Phi(X)-\Phi(x_0)>0$ and
\[kG-\dot G=2d\,(x^2-x_0^2)\,(\Phi(x)-\Phi(x_0)),\]
which has the sign of $d$ for $|x|\ne x_0$, since $\Phi$ is an increasing function of $|x|$. Here $\dv=a+dx^2+2exy$, and $2exy=(ex^2)^{\textstyle\cdot}$ integrates to zero over half of the orbit. So $\int k\,d\tau=2J$, and by \autoref{half} $J$ has the sign of $d$ on every periodic orbit. In particular all periodic orbits are hyperbolic.

Suppose that there are two, and consider $R_+-R_-$ on the interval $[X_1,X_2]$ between their amplitudes. At each zero of this function \autoref{var} gives $R_+\,\partial_X(R_+-R_-)=X^3\bigl(\exp(J_+)-\exp(-J_-)\bigr)$, which has the sign of $J$, that is, the sign of $d$. But a function whose derivative has the same sign at all its zeros has at most one zero.
\end{proof}

From now on $f>0$, and $a$ is fixed. Put $D=-d$, $B=-e$, $A=a/2$ and $t=x^2/2$. For $T\in I$ let $y=y_-(x)$ and $y=-y_+(x)$, $0\le x<X$, be the arcs in $y>0$ and $y<0$, so that $y_\pm>0$ and $y_\pm(0)=R_\pm$. The functions $V_\pm=x/y_\pm$ of $t\in(0,T)$ satisfy
\[V_\pm'=V_\pm^3+\beta V_\pm\pm(f-LV_\pm^2),\qquad L=D-\frac At,\quad\beta=B+\frac1{2t},\qquad V_\pm\to\infty\ (t\to T).\]
A prime always means $\partial_t$, and $\partial_T$, also written as an index, is taken at fixed $t$. Put $U_\pm=V_\pm\mp\frac L3$. Then
\begin{equation}\label{U}U_\pm'=U_\pm^3+EU_\pm\pm g,\qquad E=\beta-\frac{L^2}3,\quad g=f+\frac{\beta L}3-\frac{2L^3}{27}-\frac{L'}3 .\end{equation}
With $U_\pm=h\pm c$, that is, $h=\frac12(V_++V_-)>0$, this becomes
\begin{equation}\label{hc}h'=h(h^2+3c^2+E),\qquad c'=c(3h^2+c^2+E)+g .\end{equation}

\emph{The end $t=0$.} With $u=\sqrt t$, the functions $P_\pm=V_\pm/u$ solve
\[\frac{dP_\pm}{du}=2u(u^2P_\pm^3+BP_\pm)\pm2\bigl[f+(A-Du^2)P_\pm^2\bigr],\]
which is regular at $u=0$. So $V_\pm/\sqrt t$ is analytic in $(\sqrt t,T)$ up to $t=0$, with the limits $P_\pm(0)=\sqrt2/R_\pm$. The periodic orbits are the zeros of
\[\Delta=P_+(0)-P_-(0)\]
in $I$. If $a\ne0$, then $c=\frac A{3t}+O(1)$, so $c$ has the sign of $a$ for small $t$.

\emph{The tip $t=T$.} By \eqref{U}, $t$ as a function of $\eta=1/U_+$ solves the regular initial value problem
\begin{equation}\label{eta}\frac{dt}{d\eta}=\frac{-\eta}{1+E(t)\eta^2+g(t)\eta^3},\qquad t(0)=T .\end{equation}
Let $t=\vartheta(\eta)$ be its solution. It is analytic near $\eta=0$, also in its dependence on $T$, and $2(T-\vartheta(\eta))=\eta^2(1+O(\eta^2))$. Hence
\[\sigma=\sqrt{2(T-t)}\]
continues to an analytic function $\sigma=\eta+O(\eta^3)$ of $\eta$ near $0$, and this can be inverted. The arc itself belongs to $\eta>0$ and $\sigma>0$, since $U_+\to\infty$ at the tip. So $U_+$ is a meromorphic function of $\sigma$ near $\sigma=0$, with $U_+=\sigma^{-1}+O(\sigma)$, and it depends analytically on $T$.

For $1/U_-$ the same computation gives \eqref{eta} with $-g$ in place of $g$. One solution with the value $T$ at $\eta=0$ is $\vartheta(-\eta)$, and by uniqueness it is the only one. So $1/U_-=\eta>0$ belongs to the point $-\eta$ of the first problem, at which $\sigma$ has the opposite sign. In other words, the values of $U_-$ and $-U_+$ are exchanged by $\sigma\mapsto-\sigma$:
\begin{equation}\label{par}U_-(\sigma)=-U_+(-\sigma) .\end{equation}
Therefore $h=\frac12(U_++U_-)$ is odd in $\sigma$ and $c=\frac12(U_+-U_-)$ is even, with
\[h=\sigma^{-1}+O(\sigma),\qquad c=O(\sigma^2) .\]
This only uses that $E$ and $g$ are analytic at $T$. In particular it holds for constant $E$ and $g$.

\subsection{Derivatives in $T$}
I now vary the starting point $(X,0)$, that is, the tip $T$ of the arcs. This leads to the function $H$, which has the sign of $\Delta_T$, and to the function $\Omega$, which controls how $H$ itself changes.

Let
\[Y(t)=6\int_t^Thc\,dt,\qquad H=Y(0) .\]
The integral converges, since $h=O(u)$, $c=O(u^{-2})$ and $dt=2u\,du$ at $t=0$. Near the tip $hc$ is odd in $\sigma$ and $dt=-\sigma\,d\sigma$, so $Y$ is odd in $\sigma$ and $Y=O(\sigma^3)$.

Consider $S_\pm=-\partial_TV_\pm=-\partial_TU_\pm$. By \eqref{U} they solve the linear equations
\[S_\pm'=(3(h\pm c)^2+E)S_\pm .\]
At fixed $t$ one has $\sigma_T=1/\sigma$, so $\partial_T$ acts on functions of $(\sigma,T)$ as $\partial_T|_\sigma+\sigma^{-1}\partial_\sigma$. Both terms commute with $\sigma\mapsto-\sigma$, so $\partial_T$ preserves the parity in $\sigma$. Applied to $U_+=\sigma^{-1}+O(\sigma)$ and to \eqref{par} this gives
\[S_\pm=\sigma^{-3}(1+O(\sigma^2)),\qquad S_-(\sigma)=-S_+(-\sigma) .\]
So $S_\pm>0$ near the tip, and then on all of $(0,T)$. Define
\begin{equation}\label{rho}\rho=\frac{\sqrt{S_+S_-}}h>0 .\end{equation}
From \eqref{hc} and the equations for $S_\pm$ one gets
\[\Bigl(\ln\frac{S_+}{S_-}\Bigr)'=3(h+c)^2-3(h-c)^2=12hc=-2Y',\]
\[(\ln\rho)'=(3h^2+3c^2+E)-(h^2+3c^2+E)=2h^2 .\]
At the tip $S_+/S_-\to1$ and $Y\to0$, so $S_+/S_-=\exp(-2Y)$. Since $h_T=-\frac12(S_++S_-)$ and $c_T=-\frac12(S_+-S_-)$, one obtains
\begin{equation}\label{q}S_\pm=h\rho\exp(\mp Y),\qquad\rho'=2h^2\rho,\qquad h_T=-h\rho\cosh Y,\qquad c_T=h\rho\sinh Y .\end{equation}
Near the tip $S_+S_-=-S_+(\sigma)S_+(-\sigma)=\sigma^{-6}(1+O(\sigma^2))$ is even in $\sigma$. So $\sqrt{S_+S_-}=\sigma^{-3}(1+O(\sigma^2))$ continues to an odd meromorphic function. In this sense $\rho$ is even in $\sigma$, and $\rho=\sigma^{-2}+O(1)$.

At the other end, $S_\pm/\sqrt t=-\partial_TP_\pm$ is analytic in $(\sqrt t,T)$ up to $t=0$. Its value at $t=0$ is $\sqrt2\,R_\pm^{-2}\,\partial_TR_\pm$, which is positive by \autoref{var}, since $\partial_T=X^{-1}\partial_X$. Hence $\rho$ and $Y$ are analytic in $(\sqrt t,T)$ up to $t=0$. As $\Delta_T$ is the limit of $(S_--S_+)/\sqrt t=2\rho\,(h/\sqrt t)\sinh Y$, and $h/\sqrt t$ has a positive limit,
\begin{equation}\label{sgn}\operatorname{sgn}\Delta_T=\operatorname{sgn}H .\end{equation}
On a periodic orbit $R_+=R_-$, and \autoref{var} gives $\exp(J)=\lim_{t\to0}S_+/S_-=\exp(-2H)$. So
\begin{equation}\label{JH}J=-2H .\end{equation}

\begin{lemma}\label{rolle}
If $H$ has at most $n$ zeros in $I$, for every choice of $I$, then \eqref{S} has at most $n+1$ periodic orbits. If $J>0$ on every periodic orbit, there is at most one.
\end{lemma}
\begin{proof}
The first claim is Rolle's theorem for $\Delta$, by \eqref{sgn}. If $J>0$ on every periodic orbit, then $\Delta_T<0$ at every zero of $\Delta$, so $\Delta$ has at most one.
\end{proof}

Let
\begin{equation}\label{Wdef}W=Y_T+\rho\sinh Y,\qquad\omega=\frac{\rho_T}\rho,\qquad\Omega=W_T-\omega W .\end{equation}
\begin{lemma}\label{second}
(i) $W'=-2\rho'\sinh Y$ and $\Omega'=3\rho\rho'\sinh2Y$.

(ii) $W$, $\omega$ and $\Omega$ are analytic in $(\sqrt t,T)$ up to $t=0$, and $W(0,T)=H_T+\rho(0,T)\sinh H$.

(iii) Near the tip $W$ and $\Omega$ are odd in $\sigma$, $W=O(\sigma)$, and $\Omega$ has at most a simple pole at $\sigma=0$.

(iv) If $H=0$, then $H_T=W(0,T)=2\int_0^T\rho'\sinh Y\,dt$.
\end{lemma}
\begin{proof}
(i) I use \eqref{q} and $Y'=-6hc$. First
\[(Y_T)'=-6(h_Tc+hc_T)=6h\rho c\cosh Y-6h^2\rho\sinh Y=6h\rho c\cosh Y-3\rho'\sinh Y\]
and $(\rho\sinh Y)'=\rho'\sinh Y-6h\rho c\cosh Y$. The sum is $W'$. Next,
\[\omega'=(\ln\rho)'_T=(2h^2)_T=4hh_T=-2\rho'\cosh Y,\qquad(\rho')_T=(\rho\cdot2h^2)_T=\rho'(\omega-2\rho\cosh Y) .\]
So $(W')_T=-2\rho'(\omega-2\rho\cosh Y)\sinh Y-2\rho'Y_T\cosh Y$, and the terms with $\omega$ cancel in
\begin{align*}
\Omega'=(W')_T-\omega W'-\omega'W&=2\rho'\cosh Y\,(2\rho\sinh Y-Y_T+W)\\
&=6\rho\rho'\sinh Y\cosh Y .
\end{align*}
(ii) $\rho$ and $Y$ are analytic up to $t=0$ and $\rho>0$ there. Put $t=0$ in \eqref{Wdef}.

(iii) As noted above, $\partial_T$ preserves the parity in $\sigma$, and it lowers the order in $\sigma$ by at most two. As $Y=O(\sigma^3)$ is odd and $\rho=\sigma^{-2}+O(1)$ is even, $W=O(\sigma)$ and $W_T=O(\sigma^{-1})$ are odd, and $\omega=O(\sigma^{-2})$ is even. So $\Omega=O(\sigma^{-1})$ is odd.

(iv) By (iii) $W\to0$ at the tip. Integrate $W'$ and use (ii).
\end{proof}
\begin{remark}
The functions $Z_1=U_+$ and $Z_2=-U_-$ are two solutions of the same equation $Z'=Z^3+EZ+g$, and $\Omega$ is half the difference of their Schwarzian derivatives in $T$,
\[\Omega=\tfrac12\bigl(\{Z_2,T\}-\{Z_1,T\}\bigr),\qquad\{Z,T\}=\partial_T\frac{Z_{TT}}{Z_T}-\frac12\Bigl(\frac{Z_{TT}}{Z_T}\Bigr)^2 .\]
If the right side were a polynomial of degree at most two in $Z$, the equation would be a Riccati equation, its flow would consist of M\"obius maps, and $\{Z,T\}$ would not depend on $t$. So only the cubic term contributes to the derivative, and indeed $\{Z,T\}'=6Z_T^2$. This is the reason why $\Omega'=3(S_-^2-S_+^2)$ is so simple. These facts about the Schwarzian derivative are known. The case of Riccati equations and the related formulas for the derivatives of return maps are explained by \citet[Section~4.1]{Gas24}, and the formula $\{Z,T\}'=6Z_T^2$ is, in integrated form, a special case of \citet[Proposition~8(iv)]{CGP96}, where the Schwarzian derivative of the return map is used to bound the number of limit cycles of non-smooth systems.
\end{remark}

\subsection{Sign changes of $c$}
The function $c$ is half the difference of the two arcs, up to the shift $L/3$. Here I show that it changes sign less often than $g$. This is the first step of the count in \autoref{figcount}.

Let
\[g_0=f+\frac{BD}3-\frac{2D^3}{27}=-p(d/3),\]
the limit of $g$ as $t\to\infty$. If $a\ne0$, $g$ is a cubic polynomial in $1/t$ with constant term $g_0$ and leading coefficient $\frac{2A^3}{27}$. So $g$ has the sign of $a$ for small $t$, like $c$.
I say that a continuous function has $j$ \emph{sign changes} in an open interval if the interval can be divided into $j+1$ intervals on which the function is alternately $\ge0$ and $\le0$, and vanishes identically on none of them.
\begin{lemma}\label{signs}
Let
\begin{equation}\label{N}N=\nu c,\qquad\nu=\exp\Bigl(-\int(3h^2+c^2+E)\,dt\Bigr),\end{equation}
where $\nu$ is defined up to a positive factor. Then $N'=\nu g$ and $N\to0$ at the tip. If $a\ne0$, then also $N\to0$ for $t\to0$, and if $g$ has $j$ sign changes in $(0,T)$, then $j\ge1$ and $c$ has at most $j-1$ sign changes.
\end{lemma}
\begin{proof}
The equation for $N$ follows from \eqref{hc}. Since $h=\sigma^{-1}+O(\sigma)$, $\nu$ behaves like $\sigma^3$ at the tip. For $a\ne0$ and $t\to0$ the main terms of $c^2$ and $E$ are $\frac{A^2}{9t^2}$ and $-\frac{A^2}{3t^2}$, so $\ln\nu=-\frac{2A^2}{9t}+O(|\ln t|)$ and $N\to0$.

So $N$ starts at $0$ and ends at $0$, and it is strictly monotone on each of the $j+1$ intervals on which $g$ has constant sign. Hence $j\ge1$, and $N$ has no zero in the first and in the last interval, their inner end points included. On each of the other $j-1$ intervals it has at most one zero. A zero at a common end point of two of them is an extremum of $N$ and not a sign change. So $N$, and with it $c$, changes sign at most $j-1$ times.
\end{proof}

\section{The case $a\le0$}\label{neg}
In this section $f>0$. I prove that $J>0$ on every periodic orbit with $a\le0$. So all of them are repelling. Two neighbouring periodic orbits cannot both be repelling, and hence there is at most one; this is the second part of \autoref{rolle}. The section is independent of the next one, and a reader who is mainly interested in the number three can go directly to \autoref{pos}.

\subsection{A condition for $J>0$}
Define entire functions
\[\kappa(\zeta)=\frac{\exp\zeta-1-\zeta}{\zeta^2},\qquad\kappa_a(\zeta)=\frac{(\zeta-3)\exp\zeta+2\zeta+3}{\zeta^2},\qquad\kappa_d(\zeta)=\frac{(\zeta-1)\exp\zeta+1}{\zeta^2}.\]
One has $\kappa(\zeta)=\int_0^1(1-v)\exp(v\zeta)\,dv>0$ and $\kappa_d(\zeta)=\int_0^1v\exp(v\zeta)\,dv>0$ for all real $\zeta$.
\begin{proposition}\label{cert}
If $a<0$ and $9d+ae\ge0$, then $J>0$ on every periodic orbit.
\end{proposition}
\begin{proof}
Let $\zeta=ex^2$ and $\Psi=\kappa(\zeta)\bigl[x^4-xy(a+dx^2+fy^2)\bigr]+y^2$. Along solutions of \eqref{S},
\[\Psi\,\dv-\dot\Psi=y^2\bigl[a\kappa_a(\zeta)+(dx^2+3fy^2)\kappa_d(\zeta)\bigr].\]
This is a direct computation, which uses $2\kappa+\zeta\kappa'-\zeta\kappa=1$, $\kappa_d=1+(\zeta-1)\kappa$ and $\kappa_a=\kappa_d-2\kappa$. Next, $9\kappa_a\le\zeta\kappa_d$ for all real $\zeta$. Indeed $\zeta^2(\zeta\kappa_d-9\kappa_a)=(\zeta^2-10\zeta+27)\exp\zeta-17\zeta-27$ vanishes at $0$ together with its derivative, and its second derivative is $(\zeta-3)^2\exp\zeta\ge0$. As $a<0$,
\[\Psi\,\dv-\dot\Psi\ \ge\ y^2\kappa_d(\zeta)\Bigl[\Bigl(d+\frac{ae}9\Bigr)x^2+3fy^2\Bigr]>0\qquad(y\ne0).\]
As $\Psi(X,0)=\kappa(eX^2)X^4>0$, \autoref{half} with $G=\Psi$ and $k=\dv$ gives $J>0$.
\end{proof}
The function $\Psi$ is the determinant of the vector field \eqref{S} and the vector field $(\kappa x,(1+\zeta\kappa)y)$. The latter generates the dilations of the energy $\mathcal E$ of \autoref{f0}: its derivative of $\mathcal E$ is $2\mathcal E$.

\subsection{Two lemmas on periodic orbits with $a\le0$}
Seen from the origin a periodic orbit turns monotonically:
\begin{lemma}\label{angle}
If $a\le0$, then $\Theta:=y^2-x\dot y>0$ on every periodic orbit.
\end{lemma}
\begin{proof}
At $(\pm X,0)$ one has $\Theta=X^4$, and $\Theta=y^2$ where $x=0$. By symmetry one may consider the arc in $y>0$, on which $x$ increases from $-X$ to $X$. There $v=x/y$ satisfies $\dot v=\Theta/y^2$, and
\begin{equation}\label{Thv}\Theta=y^2\bigl(1-av+y^2v\,p(v)\bigr) .\end{equation}
A computation gives
\begin{equation}\label{Th}x\,\dot\Theta=2y^2(ax-y)\qquad\text{where }\Theta=0 .\end{equation}
If $\Theta$ had a zero in $x>0$, then $\dot\Theta\ge0$ at the last one. But $ax-y<0$ there, so $\dot\Theta<0$.

Suppose that $\Theta$ has a zero in $x<0$. At the first one $\dot\Theta\le0$, so $ax\ge y>0$ by \eqref{Th}. Hence $a<0$. I show that $ax=y$ is impossible. In this case $v=\frac1a$, and as $\Theta=0$, \eqref{Thv} gives $p(\frac1a)=0$. Then \eqref{Thv} shows that $\Theta=0$ at all points of the line $x=y/a$, that is, the field is tangent to this line everywhere. So the line is invariant, and a periodic orbit cannot meet it.

Therefore $ax>y$, that is, $v<\frac1a$ at the first zero. As long as $v<\frac1a$, one has $\dot\Theta<0$ at each zero of $\Theta$ by \eqref{Th}. So from now on $\Theta<0$ and $v$ decreases, and $v$ never reaches $\frac1a$. But $v=0$ at $x=0$, a contradiction.
\end{proof}

For the second lemma the plane is sheared. Let $q>0$ and $\xi=x+qy$. Then $p(\frac xy)=p(\frac\xi y-q)$, and I name the coefficients of this polynomial in $\xi/y$ like those of $p$:
\begin{equation}\label{tilde}\begin{gathered}p(v-q)=v^3-\tilde d\,v^2-\tilde e\,v-\tilde f,\\ \tilde d=d+3q,\qquad\tilde e=e-2dq-3q^2,\qquad\tilde f=-p(-q)=f+q^3+dq^2-eq .\end{gathered}\end{equation}
For $\zeta\in\mathbb R$ let $\kappa_1(\zeta)=\int_0^1u\exp(-\zeta u^2)du$ and $\kappa_3(\zeta)=\int_0^1u^3\exp(-\zeta u^2)du$. Both are positive, and integration by parts gives $\kappa_1=\zeta\kappa_3+\frac12\exp(-\zeta)$ and $\zeta\kappa_3'=\frac12\exp(-\zeta)-2\kappa_3$.
\begin{proposition}\label{shear}
Let $a\le0$ and $q>0$. If \eqref{S} has a periodic orbit, then $\tilde f>0$ or $\tilde d+a\tilde e>0$.
\end{proposition}
\begin{proof}
Let $\zeta=\tilde e\xi^2$ and
\[\Xi=\xi y\bigl[(\tilde d\xi^2+\tilde fy^2)\kappa_3(\zeta)+a\,\kappa_1(\zeta)\bigr]-\tfrac12\exp(-\zeta)y^2-\xi^4\kappa_3(\zeta) .\]
Differentiation along solutions of \eqref{S}, with the two relations for $\kappa_1$ and $\kappa_3$, gives
\begin{equation}\label{Xi}\dot\Xi=q\exp(-\zeta)\,\dot y^2-\Theta\,\Bigl[\bigl((\tilde d+a\tilde e)\xi^2+3\tilde fy^2\bigr)\kappa_3(\zeta)+\tfrac a2\exp(-\zeta)\Bigr] .\end{equation}
If $\tilde f\le0$ and $\tilde d+a\tilde e\le0$, then $\dot\Xi\ge0$ by \autoref{angle}, and $\dot\Xi>0$ at $(X,0)$, where $\dot y=-X^3$. This is impossible on a periodic orbit.
\end{proof}
\begin{remark}
The identity \eqref{Xi} has a simple origin. In the coordinates $(\xi,y)$ one has $\dot\xi=y+q\dot y$ and $\dot y=Q_1+Q_2$ with $Q_1=\xi(\tilde ey^2-\xi^2)$ and $Q_2=y(a+\tilde d\xi^2+\tilde fy^2)$. Hence along the orbit
\[\exp(-\zeta)(y\,dy-Q_1\,d\xi)=\exp(-\zeta)Q_2\,d\xi-q\exp(-\zeta)\,\dot y^2\,d\tau ,\]
and the left side is the differential of $\frac12\exp(-\zeta)y^2+\xi^4\kappa_3(\zeta)$. Therefore $q\oint\exp(-\zeta)\dot y^2d\tau=\oint\exp(-\zeta)Q_2\,d\xi$. On the other hand, let
\[k=\partial_y(\exp(-\zeta)Q_2)=\exp(-\zeta)(a+\tilde d\xi^2+3\tilde fy^2) .\]
The integral $\int_0^1s\,k(s\xi,sy)\,ds$ along the ray from the origin to $(\xi,y)$ is the bracket in \eqref{Xi}. So \eqref{Xi}, integrated over the period, says that
\[q\oint\exp(-\zeta)\dot y^2d\tau=\oint\Theta\int_0^1s\,k(s\xi,sy)\,ds\,d\tau ,\]
where $\Theta=y\dot\xi-\xi\dot y$. This is Green's theorem for the interior of the orbit, written in the coordinates $(s,\tau)$.
\end{remark}

\subsection{Periodic orbits with $a\le0$}
\begin{proposition}\label{apos}
If $d<0$ and $g_0\le0$, every periodic orbit has $a>0$.
\end{proposition}
\begin{proof}
Let $a\le0$ and take $q=-\frac d3>0$. Then $\tilde d=0$ and $\tilde f=-p(\frac d3)=g_0\le0$. As $d=-3q$, \eqref{tilde} gives $q(\tilde e-q^2)=f-\tilde f>0$. So $\tilde e>0$ and $\tilde d+a\tilde e\le0$. By \autoref{shear} there is no periodic orbit.
\end{proof}

\begin{proposition}\label{negJ}
If $f>0$ and $a\le0$, then $J>0$ on every periodic orbit.
\end{proposition}
\begin{proof}
Let $a=0$. By \autoref{aneg} $d<0$, and by \autoref{apos} $g_0>0$. So $g=g_0+\frac D{6t}>0$, and $N$ in \eqref{N} increases to $0$. Hence $c<0$, $H<0$ and $J=-2H>0$.

Let $a<0$ and write $b=-a>0$. (The coefficient $b$ of \eqref{G} is no longer in use.) By \autoref{cert} one may assume that $be>9d$. Then $g_0>0$: for $d<0$ this is \autoref{apos}, and for $d\ge0$ one has $e>0$ and $g_0=f+\frac{ed}3+\frac{2d^3}{27}$. So $g$ is negative for small $t$ and positive for large $t$, and it changes sign once or three times on $(0,\infty)$. If it changes sign once there, it changes sign at most once on $(0,T)$, and \autoref{signs} shows that $c$ has no sign change. So $c<0$ on $(0,T)$, $H<0$ and $J>0$. It remains to show that there is no periodic orbit if $g$ changes sign three times on $(0,\infty)$.

I use $q=\frac L3=\frac13\bigl(\frac b{2t}-d\bigr)>-\frac d3$ as the variable. Then
\[\Lambda(q):=-b\,g=2bq^3-9q^2+(be-5d)q-\tfrac23d^2-bf .\]
As $q$ decreases from $\infty$ to $-\frac d3$ the signs of $\Lambda$ are $+,-,+,-$. So $\Lambda$ has a positive local maximum at some $q>-\frac d3$. I fix this $q$. It is positive: this is clear if $d\le0$, and if $d>0$, then $be>9d$ and all terms of $\Lambda$ are nonpositive for $q\le0$. Let $\tilde d,\tilde e,\tilde f$ be as in \eqref{tilde}. Here $\tilde d=\frac b{2t}>0$. The conditions $\Lambda'(q)=0$ and $\Lambda''(q)\le0$ are
\[be=5d+18q-6bq^2,\qquad bq\le\tfrac32 .\]
Put $m=2\tilde d+3q(1-bq)$. Inserting the value of $be$ gives
\begin{align*}
\Lambda(q)&=2qm-\tfrac23\tilde d^{\,2}-bf-(3-2bq)q^2,\\
-b\tilde f&=\Lambda(q)+\tfrac13\tilde d\,m,\\
-(\tilde d+a\tilde e)&=(4-2bq)\tilde d+3q(1-bq).
\end{align*}
As $\Lambda(q)>0$, the first line gives $m>0$. So $\tilde f<0$ by the second line. A periodic orbit meets the ray $x=-qy$, $y>0$, and there \eqref{Thv} reads
\[\Theta=y^2\,(1-bq+q\,y^2\tilde f) .\]
By \autoref{angle} this is positive, so $bq<1$. Now the third line gives $\tilde d+a\tilde e<0$. By \autoref{shear} there is no periodic orbit.
\end{proof}

\section{The case $a>0$}\label{pos}
This is the main part of the proof. I show that $H$ has at most two zeros, so that there are at most three periodic orbits. If $g$ has one or two sign changes, a short argument is enough. If it has three, one needs to know how $H$ moves with $T$, and this is where $\Omega$ is used.

Now $f>0$ and $a>0$. By \autoref{aneg} there are no periodic orbits if $d\ge0$. So let $d<0$, that is, $D>0$. I use the interval $I$ of \autoref{arcs}, and show that $H$ has at most two zeros in $I$. Near $t=0$ both $g$ and $c$ are positive.
\begin{lemma}\label{pattern}
Let $T\in I$ and $H(T)=0$.

(i) If $g$ has at most two sign changes in $(0,T)$, then $H_T(T)<0$.

(ii) If $g$ has three, then there is $t_0$ with $Y<0$ on $(0,t_0)$ and $Y>0$ on $(t_0,T)$.
\end{lemma}
\begin{proof}
Recall that $Y'=-6hc$ and $Y(0)=Y(T)=0$. So $c$ changes sign.

(i) By \autoref{signs} $c$ changes sign once, from positive to negative. So $Y$ decreases from $0$ and then increases to $0$. Hence $Y<0$ on $(0,T)$, and $H_T<0$ by \autoref{second}(iv).

(ii) Now $N$ increases from $0$, decreases, increases, and decreases to $0$. So $c$ is positive near $0$ and near $T$. As $c$ changes sign, it is negative on one interval in between, and $Y$ decreases, increases and decreases.
\end{proof}
If $g_0\ge0$, the cubic $g$ is positive for small $t$, and it is positive for large $t$ or has a root at $1/t=0$. So it has at most two sign changes. By \autoref{pattern}(i) $H_T<0$ at every zero of $H$, and so there is at most one zero.

It remains to treat $g_0<0$. Then $g$ has one or three sign changes on $(0,\infty)$. If it has one, $H$ has at most one zero by \autoref{pattern}(i). So from now on I assume that $a>0$, $D>0$, $g_0<0$, and that $g$ has three sign changes $t_1<t_*<t_2$. They are simple zeros, and the signs of $g$ are $+,-,+,-$. Note that they do not depend on $T$.

\subsection{The zeros of $H$}
One more fact about the arcs is needed. Its proof is the subject of the next two subsections.
\begin{proposition}\label{local}
Let $T\in I$, $T>t_2$ and $0\le t<T$. If $Y(t)\le0$ then $\Omega(t)>0$.
\end{proposition}
Here it is used to count the zeros of $H$.
\begin{proposition}\label{prop}
$H$ has at most two zeros in $I$.
\end{proposition}
\begin{proof}
Recall from \autoref{second} that $W'$ has the sign of $-Y$ for $0<t<T$, that $W\to0$ at the tip, and that $W(0,T)=H_T+\rho(0,T)\sinh H$. For $T>t_2$ the function $N$ decreases to $0$ on $[t_2,T)$. So $c>0$, $Y>0$ and $W>0$ there.

\emph{Step 1: once $W\ge0$ on an arc, $W>0$ on all later arcs.} Let $\mathcal T$ be the set of all $T\in I$ with $T>t_2$ such that $W(\cdot,T)\ge0$ on $[0,t_2]$. I first show:
\begin{equation}\label{contact}\text{if }T\in\mathcal T\text{ and }W(t,T)=0\text{ for some }t\in[0,t_2],\text{ then }W_T(t,T)>0 .\end{equation}
Here $t=0$ is allowed: by \autoref{second}(ii) $W$ and $W_T$ are continuous in $(\sqrt t,T)$ up to $t=0$. One has $t<t_2$. If $Y(t)>0$, $W$ would decrease to the right of $t$ and become negative. So $Y(t)\le0$, and \autoref{local} gives $W_T(t,T)=\Omega(t,T)>0$.

Next, if $T_0\in\mathcal T$, then $W(\cdot,T)>0$ on $[0,t_2]$ for all $T>T_0$ close to $T_0$. Otherwise there are $T_n\downarrow T_0$ and $s_n\in[0,t_2]$ with $W(s_n,T_n)\le0$, and one may assume that $s_n\to\bar s$. Then $W(\bar s,T_0)=0$, so $W_T(\bar s,T_0)>0$ by \eqref{contact}, and $W_T>0$ in a neighbourhood of $(\bar s,T_0)$. For large $n$ it follows that $W(s_n,T_n)>W(s_n,T_0)\ge0$, a contradiction.

So $\mathcal T$ contains a right neighbourhood of each of its points. It is also closed in $I\cap(t_2,\infty)$. Hence with $T_0$ it contains all $T\in I$ with $T>T_0$. For such $T$ one has $W(\cdot,T)>0$ on $[0,t_2]$: at a zero $(t,T)$ one would have $W_T>0$ by \eqref{contact}, so $W(t,\cdot)<0$ just to the left of $T$, where the parameters still belong to $\mathcal T$.

\emph{Step 2: after a zero of $H$ with $H_T\ge0$ there is no further zero.} Let $H(T_0)=0$ and $H_T(T_0)\ge0$. By \autoref{pattern}(i) $g$ has three sign changes in $(0,T_0)$, so $T_0>t_2$. By \autoref{pattern}(ii) $W(\cdot,T_0)$ first increases and then decreases to $0$, and $W(0,T_0)=H_T(T_0)\ge0$. So $T_0\in\mathcal T$, and by Step 1 $W(0,T)>0$ for all $T\in I$ with $T>T_0$. If such a $T$ is a zero of $H$, this says that $H_T(T)>0$.

One has $H>0$ just to the right of $T_0$. This is clear if $H_T(T_0)>0$. If $H_T(T_0)=0$, then $W(0,T_0)=0$, and differentiating $W(0,T)=H_T+\rho(0,T)\sinh H$ one gets $H_{TT}(T_0)=W_T(0,T_0)>0$ by \eqref{contact}. So if there were zeros of $H$ to the right of $T_0$, there would be a first one, and $H_T\le0$ there, a contradiction.

\emph{Step 3: conclusion.} Suppose that $H$ has three zeros. By Step 2 the first two of them have $H_T<0$. So $H$ is negative just after the first and positive just before the second, and there is a zero with $H_T\ge0$ between them. This contradicts Step 2.
\end{proof}

\subsection{An inequality for $t>t_2$}
For $t>t_2$ let
\[\alpha(t)=\Bigl(\frac{-g(t)}2\Bigr)^{1/3}>0,\qquad K(t)=\frac1{\alpha^2}\Bigl(-E+\frac{\alpha'}\alpha\Bigr) .\]
The substitution $U_+=\alpha\hat U$, $ds=\alpha^2dt$ takes the equation of $U_+$ to
\[\frac{d\hat U}{ds}=\hat U^3-K\hat U-2 .\]
The right side has three real roots, counted with multiplicity, if and only if $K\ge3$. In the borderline case $K=3$ it is $(\hat U-2)(\hat U+1)^2$. The next lemma says that the arcs are always above this case.
\begin{lemma}\label{key}
$K(t)>3$ for all $t>t_2$.
\end{lemma}
\begin{proof}
Put $w=\frac At$ and $\varepsilon=\frac1A$. Then $L=D-w$, $\beta=B+\frac{\varepsilon w}2$, $w'=-\varepsilon w^2$ and $L'=\varepsilon w^2$. As a polynomial in $w$, $\frac{27}2g$ has leading coefficient $1$ and three positive zeros $w_1<w_2<w_3$, and $t>t_2$ means that $0<w<w_1$. Let $u_i=w_i-w>0$ and
\[m_1=\tfrac13\sum_iu_i,\qquad m_2=\tfrac13\sum_{i<j}u_iu_j,\qquad m_3=u_1u_2u_3=-\tfrac{27}2g=(3\alpha)^3 .\]
As $m_2=-\frac13\partial_wm_3$ and $m_1=-\frac12\partial_wm_2$, the formula for $g$ gives
\[m_2=L^2+\tfrac34\varepsilon L-\tfrac32\beta-3\varepsilon w,\qquad m_1=L+\tfrac94\varepsilon,\qquad\delta:=\frac{\alpha'}\alpha=\varepsilon w^2\,\frac{m_2}{m_3}>0,\]
and hence
\begin{equation}\label{mE}-3E=L^2-3\beta=2m_2-Lm_1+\tfrac34\varepsilon(D+7w) .\end{equation}
By the inequality of the means $m_2\ge m_3^{2/3}=9\alpha^2$. Also $m_2^2\ge m_1m_3$, since the difference is $\frac1{18}$ of the sum of the squared differences of the products $u_iu_j$.

If $-3E\ge9\alpha^2$, then $K\ge3+\delta/\alpha^2>3$. If $-3E<9\alpha^2\le m_2$, then \eqref{mE} gives $m_2<Lm_1$. So $L>0$ and $m_3\le m_2^2/m_1<Lm_2$, that is, $\delta L>\varepsilon w^2=L'$. I evaluate the cubic $U^3+(E-\delta)U+g$ at $U=-\frac L3$. For $\delta=0$ it is the right side of the equation of $U_+$. There $U=-\frac L3$ corresponds to $V_+=0$, and the value is $f-\frac{L'}3$. So
\[-\frac{L^3}{27}+(\delta-E)\frac L3+g=f+\tfrac13(\delta L-L')>0 .\]
With $\ell=\frac L3>0$ and $g=-2\alpha^3$ this and the inequality of the means give $\delta-E>\ell^2+\frac{\alpha^3}\ell+\frac{\alpha^3}\ell\ge3\alpha^2$.
\end{proof}

\subsection{Comparison with the borderline case}
Let $\lambda=\rho^{-1/2}$. By \eqref{q} $\lambda'=-h^2\lambda$, so $\lambda$ decreases in $t$ to the value $0$ at the tip. Near the tip $\lambda=\sigma+O(\sigma^3)$ is odd in $\sigma$, and $h\lambda\to1$. I use $\theta=\ln\lambda$ as the independent variable. It increases on the way back from the tip, where $\theta=-\infty$. \autoref{second}(i) and $Y'=-6hc$ become
\begin{equation}\label{lam}\Omega_\theta=-6\lambda^{-4}\sinh2Y,\qquad Y_\theta=6z,\qquad z:=\frac ch .\end{equation}
From \eqref{hc} one gets for all $t<T$, and with $\psi:=\alpha/h$ for $t_2<t<T$,
\begin{equation}\label{zp}z_\theta=2(z^3-z)-\frac g{h^3}=2(z^3-z+\psi^3),\qquad\psi_\theta=\psi\,(1+3z^2-K\psi^2) .\end{equation}
The function $K$ enters only in the second equation.

The reference is the system \eqref{hc} with the constants $\bar E=-3\beta_0^2$ and $\bar g=-2\beta_0^3$, where $\beta_0>0$, and with tip $T$. In derivatives with respect to the tip $\beta_0$ is kept fixed. I denote its functions by a bar. The identities of \autoref{second}(i),(iii) and \eqref{lam} hold for them as well, and $\bar z$ and $\bar\psi=\beta_0/\bar h$ solve \eqref{zp} with $K=3$.
\begin{lemma}\label{ref}
The reference solution exists on $(-\infty,T)$, and $\bar\lambda$ takes all values in $(0,\infty)$. Moreover $\bar c>0$, $\bar Y>0$ and $\bar\Omega>0$.
\end{lemma}
\begin{proof}
One has $\bar U_+'=(\bar U_+-2\beta_0)(\bar U_++\beta_0)^2$ and $\bar U_-'=(\bar U_-+2\beta_0)(\bar U_--\beta_0)^2$. So $\bar U_+>2\beta_0$ and $\bar U_->\beta_0$ for all $t<T$, and both increase. Hence the solution exists for all $t<T$ and $\bar h>\frac32\beta_0$, so $\bar\lambda\to\infty$ as $t\to-\infty$. As $\bar g<0$, $\bar N=\bar\nu\bar c$ decreases to $0$. So $\bar c>0$ and $\bar Y>0$. Therefore $\bar W'=-2\bar\rho'\sinh\bar Y<0$, and $\bar W>0$ since $\bar W\to0$ at the tip. The system is autonomous, so $\partial_T=-\partial_t$. This gives $\bar\omega=-2\bar h^2$ and $\bar\Omega=-\bar W'+2\bar h^2\bar W>0$.
\end{proof}
In the following $T\in I$ with $T>t_2$ is fixed, so that $0<t_1<t_*<t_2<T$, and I take $\beta_0=\alpha(T)$. Functions with and without a bar are compared at the same value of $\lambda$. Statements about an interval of $t$ refer to the values of $\lambda$ that belong to the arc of \eqref{S}. The words ``before'' and ``first'' are used as seen from the tip, that is, for increasing $\theta$ and decreasing $t$.
\begin{lemma}\label{comp}
One has $Y<\bar Y$ for $t_*\le t<T$, and $\Omega-\bar\Omega\to0$ as $\lambda\to0$.
\end{lemma}
\begin{proof}
On $[t_2,T)$ the function $N$ decreases to $0$, so $c>0$ and $z>0$ there.

\emph{Near the tip.} There $\psi/\lambda$ and $\bar\psi/\lambda$ are analytic and even in $\lambda$, and both have the value $\alpha(T)$ at $\lambda=0$. So $\ln(\bar\psi/\psi)\to0$ and $\bar\psi^2-\psi^2=O(\lambda^4)$. Moreover $z$ and $\bar z$ are $O(\lambda^3)$. By \eqref{zp}
\begin{equation}\label{lnpsi}\Bigl(\ln\frac{\bar\psi}\psi\Bigr)_\theta=3(\bar z^2-z^2)+K\psi^2-3\bar\psi^2 ,\end{equation}
and here the right side is $(K(T)-3)\,\alpha(T)^2\lambda^2+o(\lambda^2)$. Integration from $\theta=-\infty$ gives
\[\ln\frac{\bar\psi}\psi=\tfrac12(K(T)-3)\,\alpha(T)^2\lambda^2+o(\lambda^2) .\]
By \autoref{key} this is positive. So $\psi<\bar\psi$ near the tip, and $\bar\psi^3-\psi^3=O(\lambda^5)$.

\emph{As long as $\psi<\bar\psi$, one has $z<\bar z$.} By \eqref{zp} $\bar z-z$ solves
\[(\bar z-z)_\theta=k_1(\bar z-z)+k_2,\qquad k_1=2(\bar z^2+\bar zz+z^2-1),\quad k_2=2(\bar\psi^3-\psi^3) .\]
Let $\chi$ be a positive solution of $\chi_\theta=-k_1\chi$. As $k_1=-2+O(\lambda^6)$, $\chi$ behaves like $\lambda^2$ for $\theta\to-\infty$. So $\chi(\bar z-z)\to0$ there, and
\begin{equation}\label{chi}\chi(\bar z-z)=\int_{-\infty}^\theta\chi k_2\,d\theta .\end{equation}
If $\psi<\bar\psi$ at all points before a given one, then $k_2>0$ there, and $\bar z-z>0$ at that point.

\emph{One has $\psi<\bar\psi$ for $t_2<t<T$.} Otherwise there is a first point with $\psi=\bar\psi$. By what was just shown $\bar z>z>0$ at this point. So the right side of \eqref{lnpsi}, which is $3(\bar z^2-z^2)+(K-3)\psi^2$ there, is positive by \autoref{key}. But $\ln(\bar\psi/\psi)$ is positive before this point and vanishes there, so its derivative is not positive.

Hence $z<\bar z$ for $t_2\le t<T$. For $t_*\le t\le t_2$ one has $g\ge0$, so $z_\theta\le2(z^3-z)$, while $\bar z_\theta>2(\bar z^3-\bar z)$. So $z<\bar z$ holds there too, whatever the sign of $z$. By \eqref{lam} and integration $Y<\bar Y$ for $t_*\le t<T$.

For the second claim I use \eqref{chi} near the tip. There $k_2=O(\lambda^5)$ and $\chi$ behaves like $\lambda^2$, so $\bar z-z=O(\lambda^5)$, and then $\bar Y-Y=O(\lambda^5)$. By \eqref{lam} $\partial_\lambda(\Omega-\bar\Omega)$ is bounded. Since $\Omega$ and $\bar\Omega$ are odd meromorphic functions of $\lambda$ by \autoref{second}(iii), $\Omega-\bar\Omega$ has no pole and tends to $0$.
\end{proof}
\begin{proof}[Proof of \autoref{local}]
I claim that $Y(t')\le\bar Y(\lambda(t'))$ for all $t'\in[t,T)$. For $t'\ge t_*$ this is \autoref{comp}. Let $t'<t_*$. On $(0,t_*]$ the function $N$ first increases from $0$ and then decreases. So on $[t,t_*]$ $c$ can only change from positive to negative, and $Y$ can only decrease first and then increase. Hence $Y(t')\le\max\{Y(t),Y(t_*)\}$. Here $Y(t)\le0<\bar Y(\lambda(t'))$. Since $\bar Y$ increases with $\lambda$, also $Y(t_*)\le\bar Y(\lambda(t_*))\le\bar Y(\lambda(t'))$.

By \eqref{lam} $\Omega-\bar\Omega$ is therefore nondecreasing in $\lambda$ on $(0,\lambda(t)]$. By \autoref{comp} it starts from $0$. So $\Omega(t)\ge\bar\Omega(\lambda(t))>0$. For $t=0$ note that $\lambda(0)$ is positive and finite.
\end{proof}

\subsection{Proofs of Theorems~\ref{small} and~\ref{three}}
\begin{proof}[Proof of \autoref{small}]
(i) is \autoref{negJ} with \autoref{rolle}. (ii) follows from \autoref{aneg} and (i). (iii) By (i) and (ii) one may assume that $a>0$ and $d<0$. The condition is $g_0\ge0$, so $H$ has at most one zero, as was shown after \autoref{pattern}. \autoref{rolle} gives at most two periodic orbits.
\end{proof}
\begin{proof}[Proof of \autoref{three}]
By the reduction in the introduction one may consider \eqref{S} with $f\ge0$. For $f=0$ use \autoref{f0}. Let $f>0$. If $a\le0$ or $d\ge0$ there is at most one periodic orbit by \autoref{small}. If $a>0$ and $d<0$, $H$ has at most two zeros: this was shown after \autoref{pattern} if $g_0\ge0$ or if $g$ has one sign change, and it is \autoref{prop} otherwise. By \autoref{rolle} there are at most three periodic orbits.

Suppose that there are three, and choose $I$ such that it contains the corresponding values $T_1<T_2<T_3$. By Rolle's theorem $H$ has a zero in $(T_1,T_2)$ and one in $(T_2,T_3)$, and these are all. So $J=-2H\ne0$ at $T_1,T_2,T_3$.
\end{proof}
The proof shows a little more: if $f\ne0$ there are at most three periodic orbits, and all of them are limit cycles.

\section{Three limit cycles occur}\label{ex3}
It remains to show that the bound three is attained. I give two proofs. The first one starts from a system in which all orbits near the origin are closed, and changes it slightly. Most of the closed orbits are destroyed, and those survive, approximately, for which the gains and losses of energy caused by the change cancel over a period. The second one encloses each of the three limit cycles of an explicit system in a narrow ring.

\subsection{Three limit cycles near a centre}
\begin{theorem}\label{centre}
For $a=d=f=0$, $e=1$ system \eqref{S} has a centre. Every neighbourhood of these parameters contains parameters with three limit cycles.
\end{theorem}
\begin{proof}
Let $\mu(x)=\exp(-x^2)$ and $C=(1+X^2)\exp(-X^2)$, and write $\hat y(x)=\sqrt{1+x^2}$. For $a=d=f=0$, $e=1$ the orbit through $(X,0)$, $X>0$, is $y^2=\hat y^2-C/\mu$, and it is closed. Let $k>0$, and consider $e=1$, $d=-kf$, $a=\gamma f$ with small $f>0$. For $f=0$ the orbits cross $x=0$ transversally. So, as in \autoref{arcs}, the implicit function theorem shows that for $X$ in a compact subset of $(0,\infty)$ and small $f$ the first crossings $R_\pm$ exist and are analytic in $(X,f)$. Integrating the derivative of $\frac12\mu y^2+\int_0^xv^3\exp(-v^2)dv$ along the orbit from $(0,R_-)$ through $(X,0)$ to $(0,-R_+)$ one gets
\[\frac{R_+^2-R_-^2}{2f}=\int\mu y^2(\gamma-kx^2+y^2)\,d\tau\ \longrightarrow\ 2\int_0^X(\gamma-kx^2+y^2)\,y\,\mu\,dx\qquad(f\to0),\]
uniformly for $X$ in compact subsets of $(0,\infty)$, where $y=\sqrt{\hat y^2-C/\mu}$ on the right. The limit is $2\mathcal I(X)(\gamma-\mathcal A_k(X))$ with
\[\mathcal I(X)=\int_0^X\mu y\,dx,\qquad\mathcal A_k(X)=\frac1{\mathcal I(X)}\int_0^X\mu y\,(kx^2-y^2)\,dx .\]

\emph{Limits of $\mathcal A_k$.} As $0\le y^2\le1+X^2-C$, one has $\mathcal A_k(X)\to0$ for $X\to0$. For $X\to\infty$, dominated convergence with $0\le y\le\hat y$ gives
\[\mathcal I(X)\to\mathcal I_\infty:=\int_0^\infty\mu\hat y\,dx,\qquad\mathcal A_k(X)\to \mathcal L_k:=(k-1)m-1,\qquad m=\frac1{\mathcal I_\infty}\int_0^\infty\mu x^2\hat y\,dx .\]
Integration of $\frac d{dx}(x\mu\hat y)=\mu(\hat y-2x^2\hat y+x^2/\hat y)$ shows that $(2m-1)\mathcal I_\infty=\int_0^\infty\mu x^2/\hat y\,dx>0$. So $\mathcal L_3>0$.

\emph{How the limit is approached.} One has $kx^2-y^2-\mathcal L_k=(k-1)(x^2-m)+C/\mu$. I subtract $0=(k-1)\int_0^\infty\mu\hat y(x^2-m)\,dx$ and use $\mu(\hat y-y)=C/(\hat y+y)$. This gives
\[\frac{\mathcal I(X)(\mathcal A_k(X)-\mathcal L_k)}C=\int_0^X\Bigl(y-(k-1)\frac{x^2-m}{\hat y+y}\Bigr)dx-\frac{k-1}C\int_X^\infty\mu\hat y(x^2-m)\,dx .\]
Let $X\ge1$. The last term is bounded, since $\hat y\,|x^2-m|\le\mathrm{const}\cdot x^3$ for $x\ge1$ and $\int_X^\infty x^3\mu\,dx=\frac C2$. In the first integral I replace $y$ by $\hat y$. Since $\frac1{\hat y+y}-\frac1{2\hat y}=\frac{\hat y-y}{2\hat y(\hat y+y)}$ and $|x^2-m|\le\mathrm{const}\cdot\hat y^2$, the integrand changes by at most $\mathrm{const}\cdot(\hat y-y)$, and
\[\int_0^X(\hat y-y)\,dx\le\int_0^X\frac C{\mu\hat y}\,dx\le\frac X2(1+X^2)\exp\bigl(-\tfrac34X^2\bigr)+(1+X^2)\,\frac2X\int_{X/2}^X\exp(-X(X-x))\,dx\]
is bounded. As $x^2-m=\hat y^2-(1+m)$, one obtains for each $k$
\begin{equation}\label{asy}\frac{\mathcal I(X)(\mathcal A_k(X)-\mathcal L_k)}C=\frac{3-k}2\int_0^X\hat y\,dx+\frac{(k-1)(1+m)}2\operatorname{arsinh}X+O(1)\qquad(X\to\infty) .\end{equation}

\emph{Choice of the parameters.} For $k=3$ the first term vanishes and the second one tends to $\infty$. So there is $X_1$ with $\mathcal A_3(X_1)>\mathcal L_3$. By continuity one can choose $k>3$ with $\mathcal A_k(X_1)>\mathcal L_k>0$. For this $k$ the first term in \eqref{asy} dominates, and $\mathcal A_k(X)$ tends to $\mathcal L_k$ from below. So there is $X_2>X_1$ with $0<\mathcal A_k(X_2)<\mathcal L_k$. Let $\mathcal A_k(X_2)<\gamma<\mathcal L_k$. Then there are $X_0<X_1$ and $X_3>X_2$ with $\mathcal A_k(X_0)<\gamma<\mathcal A_k(X_3)$. So $\gamma-\mathcal A_k$ is positive, negative, positive, negative at $X_0,X_1,X_2,X_3$. For small $f$ the function $R_+-R_-$ of $X$ has the same signs. So it has at least three zeros at which it changes sign. It is analytic in $X$ and not identically zero, so its zeros are isolated. They give limit cycles, since every periodic orbit close to one of these orbits crosses the positive $x$-axis close to it.
\end{proof}
Together with \autoref{three} this proves that the maximal number of limit cycles of \eqref{G} is three. This agrees with \autoref{small}: the parameters in the proof have $a>0$, $d<0$ and, since $d=-kf$, $e=1$ and $k>3$, $-p(d/3)=f\bigl(1-\frac k3\bigr)+\frac{2d^3}{27}<0$.

\subsection{An explicit example: proof of Theorem~\ref{main}}
\autoref{main} is proved in \textsc{Lean} with rational certificates. I describe the method and the certificates. The numbers themselves are in the \textsc{Lean} files \lean{Gasull3/Data1.lean} to \lean{Gasull3/Data3.lean}. The normal form of \eqref{ex} is \eqref{exS}, that is, \eqref{S} with $a=1$, $d=-3.9$, $e=-2$ and $f=0.496$. Here $g_0=-1.298<0$, in agreement with \autoref{small}.

Write $M=1/(x^2+y^2)$ along an orbit of \eqref{ex} as a function of the polar angle $\varphi$. Where $\dot\varphi\neq0$ it satisfies a scalar differential equation $\frac{dM}{d\varphi}=\mathcal G(\varphi,M)$. I use the variables $s=\tan(\varphi/2)$ and $m=(1+s^2)^2M$, so that $(x,y)=(1-s^2,2s)/\sqrt m$. Then the equation becomes $\frac{dm}{ds}=G(s,m)$ with a rational function $G$. By the symmetry $(x,y)\mapsto(-x,-y)$ it suffices to consider half a turn, $-1\le s\le1$.
\begin{enumerate}\itemsep1pt
\item For each of the three limit cycles there is a pair of barriers $m_1(s)<m_2(s)$. They are piecewise polynomials of degree five in $s$ with rational coefficients. On both barriers $\dot\varphi<0$ is verified. This gives $\dot\varphi<0$ between them, since for fixed $\varphi$ the sign of $\dot\varphi$ is that of an affine function of $m$. The barriers are continuous, also where two pieces meet, and each of them has the same value at $s=-1$ and at $s=1$. On every piece strict differential inequalities are verified. They say that solutions on $m_1$ or $m_2$ move into the region between the barriers, forward or backward in time. So in this direction of time the map given by half a turn sends the interval $[m_1,m_2]$ at the end points into itself. It has a fixed point, and by symmetry this gives a closed solution.
\item The integral of $\partial_mG$ over half a turn, taken in the same direction of time, is bounded for every solution between the barriers, by the total change of a third continuous, piecewise polynomial function whose derivative bounds $\partial_mG$. The bound is negative. The exponential of this integral is the derivative of the half-turn map at the fixed point, and its square is the multiplier of the full turn. So the multiplier in this direction of time is less than one. Hence the closed solution is hyperbolic. It is attracting for cycles 1 and 3, and repelling for cycle 2, where the direction is backward.
\item The closed solution gives a periodic orbit of \eqref{ex}, and hyperbolicity implies that it is isolated. (This also follows from the bound for periodic orbits after the proof of \autoref{three}, but the example does not depend on the upper bound.) The three orbits are distinct, since they meet the positive $y$-axis in disjoint intervals.
\end{enumerate}
The certificates have the following sizes. The third column contains the point where the cycle meets the positive $y$-axis, and the last one the direction of time in which the interval is mapped into itself.
\begin{center}\begin{tabular}{ccccc}\toprule
cycle&pieces&$y$&length of the pieces in $s$&direction\\\midrule
1&66&$[1.6638,\,1.6806]$&$2^{-8}$ to $2^{-3}$&forward\\
2&122&$[2.1673,\,2.1696]$&$2^{-10}$ to $2^{-2}$&backward\\
3&243&$[2.18248,\,2.18249]$&$2^{-12}$ to $2^{-2}$&forward\\\bottomrule
\end{tabular}\end{center}
All conditions are polynomial inequalities over $\mathbb Q$ and are checked by the \textsc{Lean} kernel, without native code. By \autoref{three} there are exactly three limit cycles.

\section*{Acknowledgements}

The proofs, their formalisation and this manuscript were generated by AI with fairly limited
input from the human author. Claude Opus 5.6, run as an agent in Claude Code under human
direction, did most of the work on the mathematics, on the text of the manuscript and on the
\textsc{Lean} code. ChatGPT Astra 6.3 and Gemini 4 Neon were used as 
consultants for proof ideas and checking.

\appendix

\section{The formalisation}
\label{app:lean}

The theorems of this paper, and the corollary, have been formalised in the \textsc{Lean}~4 proof assistant (version 4.35.0),
using the \textsc{Mathlib} library. For the intermediate results see the list of differences below. The formalisation, with instructions for checking it, is at
\begin{center}
\url{https://github.com/johnrudge/limit_cycles}.
\end{center}
The proofs depend on no axioms other than the three standard ones of \textsc{Lean}'s logic
(propositional extensionality, the axiom of choice and quotient soundness), and they contain no
\lean{sorry}. The certificates of \autoref{main} are checked by the kernel and not by compiled code.

\paragraph{The main theorem.}
The file \lean{Challenge.lean} states that the maximal number of limit cycles of \eqref{G} is three. It
imports only \textsc{Mathlib}, and it contains all the definitions which are needed: solutions, periodic
orbits, limit cycles and the family \eqref{G}. Its proof is left open there (\lean{sorry}), as the comparison tool requires. The file \lean{Solution.lean} proves the same statement. It
reads
\begin{quote}\ttfamily\small
theorem LimitCycles.maximum\_is\_three :\\
\hspace*{2em}IsGreatest \{n : $\mathbb N_\infty$ | $\exists$ a b c d e f : $\mathbb R$,\\
\hspace*{3em}\{O | IsLimitCycle (family a b c d e f) O\}.encard = n\} 3
\end{quote}
where \lean{encard} is the number of elements of a set, which may be infinite. So some system has exactly
three limit cycles, and no system has more. This contains the first statement of \autoref{three}, and the
existence of three limit cycles, which is proved with the system of \autoref{main}. A limit cycle is
defined as in the introduction: it is the image of a nonconstant periodic solution, and some open
set which contains it contains no other periodic orbit.

The second statement of \autoref{three}, on hyperbolicity, and \autoref{main} with its explicit
coefficients are separate theorems of the development, listed below. There a periodic orbit is hyperbolic if the
integral of the divergence over a period is not zero. The theorem \lean{Gasull3.floquet} says that the monodromy matrix
fixes the velocity vector, and that its determinant is the exponential of this integral. So this exponential is
the second Floquet multiplier.

\paragraph{Correspondence.}
The file \lean{Gasull3/Paper.lean} is an index with the numbering of this paper: for example
\lean{Gasull3.Paper.thm\_1\_1} is the bound in \autoref{three}, and \lean{thm\_1\_1\_hyperbolic} its second
statement. There are entries for every theorem, proposition, lemma and corollary, and for the formulas in the
remarks. An entry may be a part of the result, or a different form of it, as described below. Here are the main entries.
The names are in the namespace \lean{Gasull3.Upper}, except \lean{Gasull3.three\_limit\_cycles} and
the two names for \autoref{centre}, which are in \lean{Gasull3.Centre}.
{\renewcommand{\arraystretch}{1.15}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.34\textwidth}>{\raggedright\arraybackslash}p{0.6\textwidth}@{}}
\hline
Paper & \textsc{Lean} (file)\\
\hline
\endhead
\autoref{three} & \lean{max\_three} (\lean{Upper/Main}), \lean{three\_hyperbolic} (\lean{Upper/Hyper})\\
\autoref{main} & \lean{three\_limit\_cycles} (\lean{Main}), \lean{example\_eq\_three} (\lean{Upper/Main})\\
\autoref{small} & \lean{small\_i}, \lean{small\_ii}, \lean{small\_ii'}, \lean{small\_iii} (\lean{Upper/Main}), \lean{small\_i\_repelling} (\lean{Upper/Hyper})\\
\autoref{corii} & \lean{problem\_ii\_le\_one}, \lean{problem\_ii\_none} (\lean{Upper/Main}), \lean{problem\_ii\_repelling} (\lean{Upper/Hyper})\\
\autoref{f0} & \lean{f\_zero\_le} (\lean{Upper/Cases}), \lean{f\_zero\_hyperbolic} (\lean{Upper/Hyper})\\
\autoref{rolle} & \lean{rolle\_two}, \lean{rolle\_three}, \lean{orb\_le\_one} (\lean{Upper/Orbits})\\
\autoref{second} & \lean{Family.second\_i}, \lean{Family.second\_ii}, \lean{Family.second\_iv} (\lean{Upper/Printed}), \lean{Family.dM'} (\lean{Upper/Schw})\\
\autoref{cert}, \autoref{negJ} & \lean{cert}, \lean{negJ} (\lean{Upper/NegA})\\
\autoref{shear}, \autoref{apos} & \lean{shear}, \lean{no\_orbit\_shear} (\lean{Upper/Shear})\\
\autoref{key} & \lean{key\_alg}, \lean{key\_sym} (\lean{Upper/KeyIneq})\\
\autoref{comp}, \autoref{local} & \lean{Family.Y\_lt}, \lean{Family.MM\_pos} (\lean{Upper/Local}), \lean{Family.MM\_tip} (\lean{Upper/SchwTip})\\
\autoref{prop} & \lean{Family.zeros\_three} (\lean{Upper/Zeros})\\
\autoref{centre} & \lean{isCentre}, \lean{three\_near\_centre} (\lean{Upper/Centre})\\
\hline
\end{longtable}}

\paragraph{Relation to the formal proof.}
The formal proofs follow the strategy of the proofs given here, but not always the same steps, and some
lemmas are formalised only in part or in a different form. These are the differences.
\begin{itemize}
\item \emph{The sign of $J$.} In the proof of the upper bound the sign of $H$ is used in place of that of $J$, in particular in Propositions~\ref{cert} and~\ref{negJ}. The two are connected by \eqref{JH}, which is a separate theorem and is needed only for hyperbolicity.
\item \emph{The arcs.} The interval $I$ is the set of all $T$ for which both arcs exist. That this is an open interval is proved from the equations and not from the annulus between two periodic orbits. That a periodic orbit gives a zero of $\Delta$ is proved by comparing arcs with different tips, and not areas. \autoref{var} is obtained from the linearised equation for $V_\pm$ and not from the determinant $\det(F,Z)$; the upper bound uses \eqref{sgn}, which is proved directly. The function $Y$ is defined by $S_+/S_-=\exp(-2Y)$, and its differential equation is a theorem.
\item \emph{\autoref{half}} is proved as printed, but the upper bound uses a version for the two arcs over $x\ge0$, whose conclusion is the sign of $H$.
\item \emph{\autoref{f0}} is proved with a slightly different test function. For $a=d=0$ it is shown that $\Delta$ vanishes identically.
\item \emph{\autoref{rolle}} is proved for $n=1$ and $n=2$, and the second statement with $H<0$ in place of $J>0$.
\item \emph{\autoref{second}.} In (ii) the value $W(0,T)$ is proved as a limit for $t\to0$. Analyticity up to $t=0$ is proved for $W$ and $\ln\rho$, and not for $\Omega$. Part (iii) is not a separate theorem, but the parity is used in this form: with $s=\sqrt{T-t}=\sigma/\sqrt2$ one has $\ln\rho=\kappa-2\ln s$, $W=\zeta/s^2$ and $\Omega=m/s^4$ near the tip, where $\kappa$, $\zeta$, $m$ are analytic in $s$, $\kappa$ is even, and $\zeta$ and $m$ are odd.
\item \emph{Lemmas~\ref{signs} and~\ref{pattern}} are proved for the sign patterns of $g$ that occur, and not for a general number of sign changes. For $a>0$ the sign of $c$ near $t=0$ is used in place of the limit of $N$. In \autoref{pattern}(i) the conclusion is $Y<0$, from which $H_T<0$ is deduced separately. \autoref{pattern}(ii) is not stated; its consequence $W\ge0$, which is used in Step~2 of the proof of \autoref{prop}, is.
\item \emph{\autoref{local}} is stated for $0<t<T$. The case $t=0$, which is needed in the proof of \autoref{prop}, is treated there, with the monotonicity of $\Omega$ near $t=0$. Step~2 of that proof does not use $H_{TT}$: after a zero of $H$ with $H_T\ge0$ one has $H\ge0$, since $H_T\ge0$ wherever $H\le0$.
\item \emph{Lemmas~\ref{ref} and~\ref{comp}.} The reference solution is normalised to $\beta_0=1$ and is given by explicit integrals, as a function of $\lambda$. So $\bar Y$ is evaluated at $\alpha(T)\lambda$, and $\bar\Omega$ is $\alpha(T)^4$ times the normalised function at $\alpha(T)\lambda$. The inequality $Y<\bar Y$ is stated for $t_*<t<T$. The limit of $\Omega-\bar\Omega$ is found by computing the coefficient of $1/\lambda$, which is $-\frac{24}5g(T)$ for both.
\item \emph{\autoref{centre}.} The asymptotic formula \eqref{asy} is replaced by one-sided estimates for $k=3$ and for $k>3$, which suffice for the choice of the parameters. That the three periodic orbits are isolated is deduced from the bound of three periodic orbits for $f\neq0$, and not from analyticity. The formal statement is that there are exactly three limit cycles.
\item \emph{\autoref{main}.} The formal proof shows that the integral of $\partial_mG$ along each closed solution is not zero, and deduces directly that the orbit is isolated. The multipliers, and which of the limit cycles are attracting, are not stated.
\end{itemize}

\paragraph{What is not formalised.}
The explanations in words are not formalised, for example the interpretation of the last formula in
the remark after \autoref{shear} as Green's theorem, and neither are the numerical values and curves in the
figures, which are not used in any proof.

\bibliographystyle{plainnat}
\bibliography{refs}

\end{document}